\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,tikz}
\usepackage[margin=1.12in]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={A density-one approximation to the Erdős–Graham two-set permutation problem},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ph}{\phi}
\newcommand{\eps}{\varepsilon}
\title{A density-one approximation to the\\ Erd\H{o}s--Graham two-set permutation problem}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct two disjoint sets of positive integers, each admitting a permutation without monotone three-term arithmetic progressions and each having $X/2+O(X/\log X)$ elements up to $X$. Their complement also admits such a permutation. Let $\alpha$ and $\beta$ be the supremal upper and lower densities of sets admitting these permutations. LeSaulnier and Vijay conjectured $\beta=1/4$ and left open whether $\beta<1$. Our construction gives $\beta\ge1/2$. Together with Geneson's $\alpha\ge2/3$, this gives $\alpha+\beta\ge7/6$, ruling out the proposed obstruction $\alpha+\beta<1$ to a two-set partition. We prove $\alpha\le39/41$ and $\beta\le17/18$, answering the question whether $\beta<1$. Every such set misses at least $\delta_\lambda N$ integers in each sufficiently large $[N,\lambda N]$ for fixed $\lambda>2$, with $\delta_\lambda>0$ independent of the set. The threshold $2$ is sharp, and one may take $\delta_3=1/33$ and $\delta_4=3/43$.
We formalize the partition theorem, the sharp interval threshold with its explicit bounds, and the extremal density bounds in Lean~4.
\end{abstract}

\section{The two-set problem and its density parameters}

Call a set $S\subseteq\N=\{1,2,\ldots\}$ \emph{permutable} if its elements can be listed, each exactly once, so that no three entries in their order of appearance form an arithmetic progression. Equivalently, for each numerical progression $x<y<z$ in $S$, the middle term $y$ must precede both endpoints or follow both. For infinite $S$, a listing is a bijection from $\N$ onto $S$. In particular, each element has finitely many predecessors.

Davis, Entringer, Graham and Simmons proved that every permutation of $\N$ contains an increasing three-term arithmetic progression \cite[Fact~3]{DEGS}. They partitioned $\N$ into three permutable sets and asked whether two suffice \cite[Concluding Remark~3, p.~89]{DEGS}. Erd\H{o}s and Graham repeated the question in their 1979 paper \cite[p.~338]{EG79} and their monograph \cite[p.~22]{EG80}. It remains open as Erd\H{o}s problem~197. Our first result gives a partition in which two of the sets already cover a set of natural density one. Write $S(X)=|S\cap[1,X]|$.

\begin{theorem}[Two permutable sets of density one half]\label{th:construction}
There are permutable sets $R,B,E$ partitioning $\N$ such that, for $X\ge2$,
\[
 R(X)=\frac X2+O\!\left(\frac{X}{\log X}\right),\qquad
 B(X)=\frac X2+O\!\left(\frac{X}{\log X}\right),\qquad
 E(X)=O\!\left(\frac{X}{\log X}\right).
\]
\end{theorem}

The relative counting error for each principal set is also $O(1/\log X)$ in every residue class modulo odd $d\le X/(\log X)^3$ (Corollary~\ref{cor:odd-moduli}). For a single permutable set $S$, Lopez proved that if $v,v+1\in S$, then $[N,2N-v+6]$ contains a missing integer for every sufficiently large $N$ \cite[Corollary~I]{Lopez}. For every fixed ratio above two we obtain a linear number of missing integers.

\begin{theorem}[Missing integers in multiplicative intervals]\label{th:window}
For every $\lambda>2$ there is a $\delta_\lambda>0$ such that every permutable set $S$ satisfies
\[
                  |[N,\lambda N]\cap(\N\setminus S)|\ge\delta_\lambda N
                  \qquad(N\ge N_0(S,\lambda)).
\]
One may take $\delta_3=1/33$ and $\delta_4=3/43$. At $\lambda=2$, for every function $\omega(N)\to\infty$ there is a permutable set $S$ for which $[N,2N]$ has fewer than $\omega(N)$ missing integers for infinitely many $N$.
\end{theorem}

Davis et al.\ also asked how large the upper and lower densities of a permutable set can be \cite[Concluding Remark~4, p.~89]{DEGS}. Write $\overline d(S)$ and $\underline d(S)$ for the limit superior and limit inferior of $S(X)/X$. In the notation of LeSaulnier and Vijay \cite{LV}, put
\[
   \alpha=\sup_{S\text{ permutable}}\overline d(S),\qquad
   \beta=\sup_{S\text{ permutable}}\underline d(S).
\]

\begin{theorem}[Density bounds]\label{th:densities}
The extremal upper and lower densities satisfy
\[
        \frac23\le\alpha\le\frac{39}{41},\qquad
        \frac12\le\beta\le\frac{17}{18}.
\]
More precisely, for every permutable $S$ and every fixed $c>0$, infinitely many $X=\lfloor c2^k\rfloor$ satisfy $|[1,X]\setminus S|>X/18$.
\end{theorem}

LeSaulnier and Vijay conjectured $\alpha=1/2$ and $\beta=1/4$, and noted that even $\beta<1$ was open \cite[p.~207]{LV}. Adenwalla subsequently highlighted the absence of an upper bound below one \cite[Section~6, Question~3]{Adenwalla}. Geneson refuted the conjecture for $\alpha$ by obtaining $\alpha\ge2/3$ with finite runs of intervals $[L4^j,2L4^j]$ trimmed at their lower ends \cite{Geneson}. The full partition into alternating dyadic intervals was ruled out by Kasel \cite{Kasel}. For $\beta$, a formalized construction already gives $\beta\ge4/15$ \cite{Omega}. Theorem~\ref{th:construction} raises this lower bound to $1/2$ and attains it with two disjoint sets, both of natural density $1/2$. The upper bounds in Theorem~\ref{th:densities} answer the strict inequality question for both $\alpha$ and $\beta$.

A partition into two permutable sets $A,\N\setminus A$ would give $\alpha+\beta\ge\overline d(A)+\underline d(\N\setminus A)=1$. LeSaulnier and Vijay suggested excluding such a partition by proving $\alpha+\beta<1$. Theorem~\ref{th:construction} and Geneson's bound together rule out this approach, since
\begin{equation}\label{eq:sum}
                          \alpha+\beta\ge7/6.
\end{equation}
The construction with one interval per layer in Section~\ref{sec:dyadic-model} also recovers Geneson's bound.

The Lean~4 proofs of Theorems~\ref{th:construction}--\ref{th:densities} are available at \url{https://github.com/Galuisss/erdos-197-lean}.

Section~\ref{sec:main} starts with alternating dyadic layers, then subdivides each layer to balance the two principal colours. A slowly increasing height gives each colour an infinite enumeration. Section~\ref{sec:third} orders the points transferred to the third set and counts all three sets.

Section~\ref{sec:upper} studies prefixes of a single enumeration. In a nearly full interval with $\lambda>2$, two consecutive early entries force a half-filled prefix to occupy asymptotically half of every fixed residue class. Sampling a long progression then contradicts the separation of its parity classes. For explicit bounds we count pairs separated by a cut of the enumeration. The reflection constraints force many such pairs, whereas finite admissible rows give a computable upper bound on their number. A single-difference count gives the constants for $[N,3N]$ and $[N,4N]$. For $\alpha$ and $\beta$ we count two differences, $\Delta$ and $2\Delta$, on the same row of marks. Averaging over nested moduli relates that count to a cut in an extremal initial segment for $\alpha$, and to cuts on successive doubling scales for $\beta$.

\section{Ordering the two principal sets}\label{sec:main}

\subsection{A model with one interval per layer}\label{sec:dyadic-model}
Give every integer in the dyadic layer $I_k=[2^k,2^{k+1})$ the same nominal colour, red for even $k$ and blue for odd $k$. Doubling reverses the colour. The red progression $1,16,31$ shows where a triple can survive. Its last two terms are the first and last integers of the same red layer. More generally, take a monochromatic progression $x<y<z$ with $y\in[P,2P)$, where $P=2^k$. Since $z=2y-x<4P$ and the next layer has the opposite colour, $z$ also lies in $[P,2P)$. Thus
\[
                       x=2(y-P)+(2P-z).
\]
Both summands are nonnegative. If $x$ is small, $y$ is within $x/2$ of the left boundary and $z$ is within $x$ of the right one. Transferring a neighbourhood of either boundary to $E$ breaks the triple whenever its width exceeds $x$. The stage spacing ensures this for an $x$ from a sufficiently early stage (Lemma~\ref{lem:local}).

With just the powers of two as boundaries, we usually select alternate ones for transfer. Each stage consists of finitely many layers. Within a stage, comparing binary digits from the least significant bit makes the middle term of a progression come first or last. Across stages we use a slowly increasing height so that every retained point has finitely many predecessors. Each height increase affects one residue class, giving the second kind of transfer to $E$. We list the exceptional points in finite groups. When both $P$ and $2P$ are selected, their group lists the larger centre first. A triple with $y,z$ in these respective neighbourhoods and $x$ in an earlier group then appears as $x,z,y$. Section~\ref{sec:counts} verifies these orders and bounds the number of transfers up to $X$ by $O(X/\log X)$.

The nominal red set $R_0$ occupies the layers $[4^i,2\cdot4^i)$. The following blue layer adds no red points, so
\[
 R_0(2\cdot4^j-1)=R_0(4^{j+1}-1)=1+4+\cdots+4^j=\frac{4^{j+1}-1}{3}.
\]
The red proportion rises to $2/3+o(1)$ through a red layer and falls to $1/3$ through the next blue one. Blue has the complementary proportions. After the sparse transfers, each retained colour still has lower density $1/3$ and upper density $2/3$.

To obtain density $1/2$ we need balance even partway through a layer. If $[P,2P)$ is divided into $m$ equal intervals with alternating colours, the red and blue lengths on every initial segment differ by at most $P/m$. Consecutive full intervals cancel in pairs. Taking $m$ of order $k$ gives an error $O(P/k)$ per layer, which sums to $O(X/\log X)$ up to $X$. We grow the grid one split at a time. In the phase pattern a colour $c$ becomes $c,\bar c,c$, so only the middle child loses the colour reversal under doubling. We transfer that child, slightly enlarged, to $E$ in the old layer. Exact thirds would put the first three left endpoints at $1,4/3,5/3$, themselves in arithmetic progression. The small perturbations in Lemma~\ref{lem:grid} preserve the prefix estimate and ensure that in any near-progression of distinct centres the largest is exactly twice the middle one.

\subsection{Binary order and a moving integer part}
Write $b_i(n)$ for bit $i$ of $n$, starting with the least significant bit, and put
\[
                     \ph(n)=\sum_{i\ge0} b_i(n)2^{-i-1}.
\]
This is injective. If $x,y=x+d,z=x+2d$ and $2^v\Vert d$, the bits below $v$ agree and bit $v$ of $y$ differs from that of both $x$ and $z$. Thus $\ph(y)$ lies on the same side of $\ph(x)$ and $\ph(z)$. On a finite interval this is the classical recursion that separates the two parity classes and orders each recursively \cite[p.~81]{DEGS}. Ardal, Brown and Jungi\'c give the same order on the nonnegative integers using the key $2\ph(n)$ \cite[Section~5, remark~2]{ABJ}.

On all of $\N$, Hirose and Saito showed that an order type admits such an arrangement exactly when it is countably infinite and has no isolated point in the order topology \cite[Theorem~1.1]{HS}. For the order by $\ph$, every $2^j$ with $j\ge1$ precedes $1$. To obtain an enumeration of each principal colour, we use the lexicographic key
\begin{equation}\label{eq:key}
              \big(\lfloor a+\ph(n)\rfloor,\ph(n)\big),
\end{equation}
where the height $a$ is constant on each of a sequence of finite stages and increases slowly to infinity. At fixed height the key orders points exactly as $\ph$ does. An increase by $1/q$, with $q$ a power of two and $qa$ integral, changes the integer part for precisely one interval $[i/q,(i+1)/q)$ of addresses. Those addresses correspond to one residue class modulo $q$. Most points of this class near the change of height will go into $E$.

Figure~\ref{fig:construction} shows where the three transfers enter the refined construction. Away from the middle child of a split, doubling still reverses the nominal colour. The boundary argument of Section~\ref{sec:dyadic-model} now applies near a grid boundary $\xi$ and its double.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  every node/.style={font=\small,align=center},
  box/.style={draw=black!65,inner xsep=5pt,inner ysep=4pt},
  rule/.style={box,text width=4.15cm,minimum height=1.98cm},
  result/.style={box,text width=6.45cm,minimum height=2.15cm},
  line/.style={draw=black!75},arrow/.style={line,->,>=stealth}]
\node[box,text width=10.4cm] (grid) at (0,0)
  {\textbf{Assign nominal colours on dyadic layers}\\
   Alternate red and blue across the leaves of the phase grid.
   Reverse the starting colour at each new layer.};
\node[rule] (split) at (-4.85,-2.20)
  {\textbf{At a split}\\
   Take the enlarged middle child in the old layer.};
\node[rule] (boundary) at (0,-2.20)
  {\textbf{At a selected boundary}\\
   Take the interval of radius $w(\xi)$ about its centre $\xi$.};
\node[rule] (height) at (4.85,-2.20)
  {\textbf{At a height increase}\\
   Take that colour's changing class outside the strips at its right endpoints.};
\node[box,fill=black!5,text width=6cm] (test) at (0,-4.05)
  {Does any transfer rule take the point?};
\node[result] (principal) at (-3.82,-6.19)
  {\textbf{Retain the point in $R$ or $B$}\\
   Order each colour by its own height $a$ and binary address $\ph(n)$, using \eqref{eq:key}.};
\node[result] (exception) at (3.82,-6.19)
  {\textbf{Put the point in $E$}\\
   List groups by position. Use $\ph$ within each group. At a change of selections, order centres largest first and use $\ph$ within each interval.};
\draw[line] (grid.south) -- (0,-1.00);
\draw[arrow] (0,-1.00) -| (split.north);
\draw[arrow] (0,-1.00) -- (boundary.north);
\draw[arrow] (0,-1.00) -| (height.north);
\draw[line] (split.south) |- (0,-3.48);
\draw[line] (height.south) |- (0,-3.48);
\draw[arrow] (boundary.south) -- (test.north);
\draw[line] (test.south) -- (0,-4.77);
\draw[arrow] (0,-4.77) -| node[pos=.33,above,inner sep=2pt]{No} (principal.north);
\draw[arrow] (0,-4.77) -| node[pos=.33,above,inner sep=2pt]{Yes} (exception.north);
\end{tikzpicture}
\caption{Construction of the three orders. Apply the transfer rules on the full grid according to Table~\ref{tab:operations}. Restricting the three lists to a common tail and translating gives the partition of $\N$. The layer counts in Section~\ref{sec:counts} give density $1/2$ for $R,B$ and zero for $E$.}\label{fig:construction}
\end{figure}

\subsection{The phase grid}
The phase of a point $n$ in layer $I_k$ is $n/2^k$. The phase interval $[1,2)$ starts as a single leaf. In round $r\ge1$, split the $3^{r-1}$ leaves present at the start of the round, from left to right, into three nearly equal subintervals. The two new cut points are taken within $\eps_r$ times the parent length of its two trisection points, where $\eps_r=2^{-10}3^{-2r}$. All intervals are left closed and right open. With $m$ current leaves, let $A$ be their left endpoints (the phase $2$ is represented by $1$ in the next layer), and let $\mathcal D(A)=\{2^j a:a\in A,\ j\in\Z\}$.

\begin{lemma}\label{lem:grid}
The cuts can be chosen successively with the following properties, including partway through any round.
\begin{enumerate}
\item Every leaf has length $\asymp 1/m$. If $e(u)$ is the index of the leaf containing $u$, numbered from zero at the left, then
\[
             \sup_{1\le t\le 2}\left|\int_1^t(-1)^{e(u)}\,du\right|=O(1/m).
\]
\item There is $\eta\gg m^{-22}$ such that, for $U\le V\le W$ in $\mathcal D(A)$, the inequality $|U+W-2V|\le\eta W$ implies either $U=V=W$, or $W=2V$ and $U<W/128$. Also $|W-2V|\le\eta W$ implies $W=2V$.
\end{enumerate}
\end{lemma}

The proof in Appendix~\ref{app:grid} selects dyadic rational boundaries and gives the separation by clearing denominators. When a leaf splits, only its middle child changes the parity of its index. Two successive middle children, viewed at the steps when they are created, have distance $\gg1/m$ in phase. Within a round their parents are consecutive and the outer thirds separate the children. Between rounds the parents are at opposite ends of $[1,2)$, except at the first split, where the next parent is the left child of the root and its own outer third gives the separation. Each new middle child is also at distance $\gg1/m$ from both ends of the phase interval.

\subsection{Choosing the scales}
Write $M_l=2^{t_l}$ for the start of stage $l$, so its layers have indices $t_l\le k<t_{l+1}$. Fix a layer $[P,2P)$, $P=2^k$, in this stage. Let $m$ be its number of leaves and $\eta_k$ the separation parameter of Lemma~\ref{lem:grid} for the refined grid through layer $k+2$. Write $w(v)$ for the radius removed around a selected boundary $v$. The construction uses the following estimates on the tail.

\emph{Progressions across stages.} We require
\begin{equation}\label{eq:scale-separation}
             M_{l-1}=o(w(P)),\qquad w(P)=o(\eta_k P).
\end{equation}
The first estimate puts $z=2y-x$ within one boundary width of $2y$ whenever $x\le M_{l-1}$. The second lets us replace points of a progression by the centres of their neighbourhoods and apply the grid separation. We take $w$ eventually increasing with $w(2v)/w(v)\to2$, so these comparisons also apply in the adjacent layers.

\emph{Counts and heights.} For the modulus $q_j$ of a nearby height increase, the estimates are
\begin{equation}\label{eq:scales}
           m\asymp k,\qquad m w(P)=O(P/k),\qquad q_j\asymp k.
\end{equation}
The first estimate gives leaf length $\asymp P/k$ and, by Lemma~\ref{lem:grid}(1), colour discrepancy $O(P/k)$ before rounding. The second bounds the total length of the boundary neighbourhoods by $O(P/k)$. The third bounds the number of points in the residue class affected by a height increase by $O(P/k)$. For each colour the successive $q_j$ must also be nondecreasing powers of two with $\sum_j 1/q_j=\infty$. This makes each old height a multiple of $1/q_j$ and the heights tend to infinity.

Take $t_0=0$ and set
\[
 t_{l+1}-t_l=1000+\lceil240\log_2(l+2)\rceil,\qquad
 w(v)=\frac{v}{(1+\log_2 v)^{100}} .
\]
At the $j$th height increase of a given colour, let $q_j$ be the smallest power of two at least $j\lceil\log_2(j+1)\rceil$. Consecutive operations are twenty stages apart, so their groups, which extend at most five stages in either direction, are disjoint. A cycle of three operations takes $60$ stages, and the two colours alternate height increases over $120$ stages (Table~\ref{tab:operations}). Each batch splits one leaf per layer in the first half of its stage, adding two leaves per split. By stage $l$ there have been $O(l\log(l+2))$ splits, and the batches between $l/2$ and $l-1$ alone give the matching lower bound. Thus $m\asymp k\asymp l\log(l+2)$ and $q_j\asymp j\log(j+1)\asymp k$ for an increase within any fixed number of stages of $l$. In particular $\sum_j1/q_j$ diverges.

The three exponents enter through
\[
 \frac{M_{l-1}}{P}=O(l^{-240}),\qquad
 \frac{w(P)}P=(1+k)^{-100},\qquad
 \eta_k\gg k^{-22}.
\]
The grid supplies the exponent $22$ even after the next two layers of refinement. Choosing $100>22$ makes the deleted neighbourhoods narrow enough for the grid separation test. Choosing $240>100$ makes them wide enough to absorb an endpoint from stage $l-1$. The additive $1000$ leaves room for the six layers grouped around a change of selections. Neighbouring boundaries, including those on either side of a layer end, are $\gg P/k$ apart. Their neighbourhoods are therefore disjoint on the tail.

\subsection{The operation timetable}
For each real $v\ge1$ in layer $k$, its nominal colour is $k+e(v/2^k)\pmod 2$, with $0$ red and $1$ blue. Consecutive nominal intervals have opposite colours, including across powers of two, since the number of leaves is odd. A boundary is a point $\xi=2^k a$ with $a$ a current left endpoint. When $\xi$ is selected, transfer to $E$ the integers within $w(\xi)$ of it. Write $G$ for the union of these intervals of integers. Both heights start at zero, and initially the even layers are selected on the single ray.

\begin{table}[htb]
\centering\small
\caption{Operations at stage $s$ and their groups in $E$, for $r=0,1,\ldots$.}\label{tab:operations}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.18\linewidth}@{\hspace{.025\linewidth}}>{\raggedright\arraybackslash}p{.39\linewidth}@{\hspace{.025\linewidth}}>{\raggedright\arraybackslash}p{.38\linewidth}@{}}
\hline
Stage & Grid, selections and heights & Group and order in $E$ \\ \hline
Split batch\newline $s=60r+20$ &
Split at the end of each of the first $\lfloor(t_{s+1}-t_s)/2\rfloor$ layers. After a split in layer $k$, select each new ray first in layer $k+2$. &
Group the enlarged middle children in the old layers with all $G$-intervals centred in $[M_{s-5},M_{s+5})$. Use $\ph$. \\[2pt]
Change selections\newline $s=60r+40$ &
Select every boundary in layers $t_s,t_s+1$, then the left endpoints of the colour whose height increases next. &
Group the $G$-intervals centred in layers $t_s-2,\ldots,t_s+3$. Use decreasing centre order and $\ph$ within each interval. \\[2pt]
Height increase\newline $s=60r+60$ &
At $M_s$ raise one colour by $1/q_j$, alternating colours at successive increases. Apply the residue-class transfer in stages $s-3,\ldots,s+2$. &
Group the height transfers with all $G$-intervals centred in $[M_{s-5},M_{s+5})$. Use $\ph$. \\[2pt]
Between operations &
Keep the grid and heights fixed and continue the alternating selections on each ray. &
Each $G$-interval outside the listed groups forms its own group, ordered by $\ph$. \\ \hline
\end{tabular}
\end{table}

\paragraph{Splits.} A split at the end of layer $k$ changes the grid starting in layer $k+1$. If $J$ is the middle child, transfer the integers in the old layer at distance at most $w(2^k)$ from $2^kJ$ to $E$. This transition interval lies inside the layer since $J$ is $\gg1/k$ from either end in phase. Keep the selections on old rays. On each new ray leave the boundary in layer $k+1$ unselected, select the one in $k+2$, and alternate thereafter until a change of selections. Figure~\ref{fig:split} shows the first split.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \node[anchor=east] at (-.15,1.22) {layer $k$};
  \node[anchor=east] at (-.15,.34) {layer $k+1$};
  \fill[black!15] (2.4,1) rectangle (4.8,1.44);
  \draw (0,1) rectangle (7.2,1.44);
  \draw[dashed] (2.4,1.44) -- (2.4,.56) (4.8,1.44) -- (4.8,.56);
  \draw (0,.12) rectangle (7.2,.56);
  \draw (2.4,.12) -- (2.4,.56) (4.8,.12) -- (4.8,.56);
  \foreach \x/\upper/\lower in {1.2/c/\bar c,3.6/c\to E/c,6/c/\bar c} {
    \node at (\x,1.22) {$\upper$}; \node at (\x,.34) {$\lower$};
  }
  \foreach \x/\name in {0/1,2.4/u,4.8/v,7.2/2} {
    \node[below] at (\x,.09) {$\name$};
  }
  \foreach \x in {2.4,4.8} \draw[fill=white] (\x,.12) circle (1.7pt);
\end{tikzpicture}
\caption{The first split in phase coordinates. In layer $k$ the parent has nominal colour $c$. Its shaded middle child $[u,v)$ goes to $E$ together with a small enlargement. In the next layer the outer children have the opposite colour $\bar c$. The open circles mark the two boundaries left unselected at birth.}\label{fig:split}
\end{figure}

\paragraph{Change of selections.} With the grid fixed, the left endpoints of a given colour occur in alternate layers on each ray. The two fully selected layers join the old alternation to the new one. Thus for every existing boundary $\xi$, at least one of $\xi,2\xi$ is selected. Both may be selected near the change. This can happen only with their layer indices in $[t_s-1,t_s+2]$ at a change stage $s$, so the six layers in Table~\ref{tab:operations} keep both centres in one group.

\paragraph{Height increase.} In stages $s-3$ through $s+2$, transfer the points of the designated nominal colour in the one residue class whose integer part changes in \eqref{eq:key}. In each nominal interval of that colour, with right endpoint $\xi$, exempt the points in $[\xi-10w(\xi),\xi)$. The exempted points outside $G$ retain their nominal colour. Write $H$ for the height transfers outside $G$. This leaves a neighbourhood of each right endpoint free of $H$ for the comparison in Lemma~\ref{lem:transferred-upper}.

Apply the transfers on the full grid, then restrict all sets, groups and orders to $T=[M_{l_0},\infty)\cap\N$ for a sufficiently large stage index $l_0$. In $T$ the transferred points form $E$ and the remaining red and blue points form $R$ and $B$. Translation by $1-M_{l_0}$ carries this partition onto $\N$ and preserves progressions.

\subsection{Verification of the principal orders}\label{sec:principal-check}
Order each principal colour by \eqref{eq:key} with its own height. Each integer part gives a finite set of points because $\sum_j1/q_j=\infty$ for each colour. Listing by that key therefore gives an actual enumeration. Table~\ref{tab:progression-cases} collects the cases for this order and for the order on $E$.

\begin{lemma}[Localization in the principal colours]\label{lem:local}
If $x<y<z$ is a progression retained by a principal colour and $y$ belongs to stage $l$, then $x>M_{l-1}$. Its three stage indices differ by at most two.
\end{lemma}
\begin{proof}
Suppose $x\le M_{l-1}$ and put $v=z/2=y-x/2$. A retained triple would have $y$ and $2v$ of the same nominal colour, although $v$ is only $x/2$ to the left of $y$. There are two ways this could happen.

If the layer $k$ of $v$ splits at its upper end and $v$ is in the middle child being flipped, $v$ and $2v$ have the same nominal colour. Since $v>M_l/2$, a layer containing $v$ below $M_l$ would be the last of stage $l-1$, which never splits. Thus $2^k\ge M_l$. The transition interval covers the whole middle child and extends by $w(2^k)$ on either side within the layer. By \eqref{eq:scale-separation}, $y-v=x/2<w(M_l)\le w(2^k)$, so $y$ is transferred.

In every other case $v$ has the opposite nominal colour to $2v$, hence to $y$. The interval $(v,y]$ crosses a unique boundary $\xi$, since its length is smaller than the boundary spacing. If $v<M_l$, that boundary is $M_l$ itself. Otherwise $\xi>v\ge M_l$. Now
\[
                 0\le y-\xi\le x/2,\qquad 0\le 2\xi-z\le x .
\]
Both widths exceed $x$ by \eqref{eq:scale-separation}. Selecting $\xi$ therefore removes $y$, and selecting $2\xi$ removes $z$. The selection rules guarantee at least one of the two. This proves $x>M_{l-1}$. Finally $z<2y<2M_{l+1}\le M_{l+2}$, so the three stages lie between $l-1$ and $l+1$.
\end{proof}

Consider the comparison of the middle term with either endpoint. If their heights are equal, the comparison agrees with $\ph$. If they differ, the triple crosses a height increase at stage $s$. Its stage indices span at most two by Lemma~\ref{lem:local}, so this is the only height increase it crosses. All three terms are within the transfer stages $s-3,\ldots,s+2$ in Table~\ref{tab:operations}. For a point outside the changing residue class, either height gives the same integer part. If either point being compared is outside that class, compare at the height of the other point to obtain the $\ph$ comparison.

It remains to compare a middle term and an endpoint both in the changing class. Their reflection, the other endpoint, is in the same class. All three survived the height rule, so each is in the left neighbourhood of a right endpoint of the designated colour. These endpoints are in numerical order, since the neighbourhoods are disjoint, and differ from the three terms by at most ten local widths. Lemma~\ref{lem:grid} and \eqref{eq:scale-separation} make all three endpoints equal or the two larger ones exact doubles. Throughout these stages the grid is fixed, and doubling a right endpoint of the designated colour gives a left endpoint of that colour. This excludes the doubling case. The left neighbourhood of a single boundary lies within one stage, since all stage boundaries are grid boundaries and the neighbourhood is shorter than the spacing. Its three heights agree. This proves that in both principal orders the middle term is an extremum of every progression.

\section{Ordering the third set and counting all three sets}\label{sec:third}

\subsection{Finite groups for the third order}
Order the groups in Table~\ref{tab:operations} by increasing numerical position. To see that their supports are disjoint and occur in this order, consider a height or split stage $s$. Its group contains a consecutive range of $G$-centres. All further points transferred by the operation lie in $[M_{s-3},M_{s+3})$, inside that range of stages. At the ends of the range the boundary widths are smaller than the gap to the next centre. The change-of-selections groups likewise use consecutive centres, and successive operations are twenty stages apart. This also shows that if two transfer rules apply to a point, they assign it to the same group.

Each group is finite and their least elements tend to infinity. Infinitely many selected boundaries have $w(\xi)>1$, so the within-group orders in Table~\ref{tab:operations} give an enumeration of $E$. In a change-of-selections group the interval at $2\xi$ precedes the one at $\xi$ whenever both occur.

\begin{proposition}\label{prop:third}
The enumeration of $E$ avoids all monotone three-term arithmetic progressions.
\end{proposition}

Table~\ref{tab:progression-cases} gives the cases for all three lists. In the order by $\ph$, the middle term $y$ is an extremum by the first differing bit. The only other order needed for a retained triple is $x,z,y$, with $y$ last. To decide which applies in $E$, first locate the upper terms. Since $y<z<2y$, a height or split transfer of either one puts both near the same operation. When both are in $G$, their centres determine the order.

\begin{table}[htbp]
\centering\small
\caption{Classification of numerical progressions $x<y<z$ with $x+z=2y$. In the principal colours, $l$ is the stage of $y$. In $E$, $G$ is the union of the selected boundary neighbourhoods.}\label{tab:progression-cases}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}@{\hspace{.035\linewidth}}>{\raggedright\arraybackslash}p{.64\linewidth}@{}}
\hline
Position of the terms & Transfer or order of the terms \\ \hline
\multicolumn{2}{@{}l}{\textbf{One nominal principal colour}} \\[2pt]
$x\le M_{l-1}$ &
The split interval removes $y$, or a selected boundary near $y$ or $z$ removes that term (Lemma~\ref{lem:local}). \\[3pt]
All retained, same height &
The key \eqref{eq:key} orders the triple by $\ph$. \\[3pt]
All retained, across a height increase &
Lemma~\ref{lem:local} allows just one increase. If $y$ and an endpoint are both in the changing class, all three are in it. Survival then forces a common right endpoint and a single height, ruling out the crossing. In the remaining cases both comparisons with $y$ agree with $\ph$ (Section~\ref{sec:principal-check}). \\[3pt]
\hline
\multicolumn{2}{@{}l}{\textbf{All three terms in the exceptional set $E$}} \\[2pt]
$y$ or $z$ outside $G$ &
All three lie in one height or split group, ordered by $\ph$ (Lemma~\ref{lem:transferred-upper}). \\[3pt]
$y,z\in G$ and $x\in G$ &
Their centres coincide, or the upper centres are $V,2V$ with $x$ in an earlier group. The orders are respectively $\ph$ and $x,z,y$ (Lemma~\ref{lem:boundary-upper}). \\[3pt]
$y,z\in G$ and $x\notin G$ &
The group of $x$ contains all three and uses $\ph$, or $x$ is earlier and the upper centres are $V,2V$, giving $x,z,y$ (Lemma~\ref{lem:boundary-upper}). \\
\hline
\end{tabular}
\end{table}

\begin{lemma}[An upper term outside $G$]\label{lem:transferred-upper}
If $y$ or $z$ belongs to $E\setminus G$, then $x,y,z$ lie in the same height or split group.
\end{lemma}
\begin{proof}
Let $s$ be the stage of that operation. The transferred upper term lies in $[M_{s-3},M_{s+3})$. The other upper term is within a factor two of it, so any associated $G$-centre lies in $[M_{s-5},M_{s+5})$. No other operation has a transfer in this range. Thus both upper terms are in the group for $s$. If $x$ were in an earlier group, then
\[
             x\le F:=2M_{s-5},\qquad |z-2y|=x\le F=o(w(y)).
\]
Indeed $y\ge M_{s-3}/2$ and \eqref{eq:scale-separation} at $P=M_{s-3}$ gives $M_{s-5}\le M_{s-4}=o(w(M_{s-3}/2))$. We show why neither operation can produce the upper terms this close to doubling.

\emph{Height group.} The grid is fixed. Its selected centres near $y,z$ are left endpoints of the designated colour. Around every right endpoint $D$ the interval of radius $9w(D)$ is free of $H$. On the left this follows from the exemption of width $10w(D)$, and on the right the nominal colour changes. We locate an $H$ point in one of these intervals in each of the three cases.
\begin{itemize}
\item If $y,z\in H$, then $z/2$ and $y$ have opposite colours. Their distance $x/2$ is smaller than the boundary spacing, so $(z/2,y]$ crosses just the left endpoint $\xi$ of the interval containing $y$. Its double is a right endpoint and $|z-2\xi|\le F$.
\item If $y\in G$ has centre $\xi$ and $z\in H$, the right endpoint is $2\xi$, with $|z-2\xi|\le 2w(\xi)+F$.
\item If $z\in G$ has centre $\xi$ and $y\in H$, the right endpoint is $\xi/2$, with $|y-\xi/2|\le (w(\xi)+F)/2$.
\end{itemize}
In each case the distance is less than nine widths at the indicated right endpoint, since $F=o(w(y))$ and $w(2v)\sim2w(v)$.

\emph{Split group.} A transition point in layer $j$ is within $w(2^j)/2^j=o(1/j)$ in phase of its middle child, which lies $\gg1/j$ from either end of the layer. Thus if either upper term is a transition point, $|z-2y|\le F$ puts $y,z$ in consecutive layers $k,k+1$. With $P=2^k$ their phases differ by
\[
                     \frac{y}{P}-\frac{z}{2P}=\frac{x}{2P}.
\]
Two transition points would therefore require consecutive middle children to be within $O((w(P)+F)/P)=o(1/k)$ of each other. Their phase gap is $\gg1/k$ by the construction after Lemma~\ref{lem:grid}.

If the other upper term is in $G$, its centre must be within the same $o(1/k)$ in phase of the transition child. In the preceding layer every boundary is at least an outer child's width from that child. In the following layer the only closer boundaries are its two endpoints, both unselected at birth (Figure~\ref{fig:split}). This rules out an earlier group for $x$.
\end{proof}

\begin{lemma}[Both upper terms in $G$]\label{lem:boundary-upper}
Suppose $y,z\in G$ and let $V,W$ be their centres. Then the three terms lie in a group ordered by $\ph$, lie in a single $G$-interval, or satisfy $W=2V$ with $x$ in a group preceding the change-of-selections group of $y,z$.
\end{lemma}
\begin{proof}
If $x\in G$ as well, let $U$ be its centre. The disjoint intervals give $U\le V\le W$. Replacing each term by its centre in $x+z-2y=0$ costs $O(w(W))$. By \eqref{eq:scale-separation} this is within the tolerance of Lemma~\ref{lem:grid} on the common refined grid. Thus either $U=V=W$, giving a single interval, or $W=2V$ and $U<W/128$. In the latter case the two selected centres $V,2V$ belong to a single change-of-selections group. Its six consecutive layers have largest-to-smallest centre ratio less than $2^6=64$. Hence $U<W/128$ puts $x$ in an earlier group.

If $x\notin G$, its height or split group at stage $s$ uses $\ph$. Suppose $z$ lies outside that group, hence later. The group ranges in Table~\ref{tab:operations} give
\[
             M_{l_0}\le x<M_{s+3},\qquad z\ge M_{s+5}/2.
\]
Thus $s\ge l_0-2$ and \eqref{eq:scale-separation} at $P=M_{s+5}$ gives $M_{s+3}=o(w(M_{s+5}/2))$. On the chosen tail $x\le w(z)$. Discarding this small endpoint leaves the two-centre estimate
\[
               |W-2V|\le w(W)+2w(V)+x=O(w(W)).
\]
The two-term part of Lemma~\ref{lem:grid} now forces $W=2V$. Once again their double selection places $y,z$ in one change-of-selections group, later than the group of $x$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:third}]
A triple in a height or split group, or in any single $G$-interval, is ordered by $\ph$, which makes its middle term an extremum. By Lemmas~\ref{lem:transferred-upper} and~\ref{lem:boundary-upper}, in the remaining case $x$ occurs first and the change-of-selections group lists centre $2V$ before centre $V$. The order is $x,z,y$.
\end{proof}

\subsection{Counts in initial intervals}\label{sec:counts}
In layer $[P,2P)$ with $P=2^k$, the difference between the two nominal counts in any initial segment is $O(P/m+m)$. Indeed, integrate the alternating indicator difference from $1$ to the terminal phase using Lemma~\ref{lem:grid}(1), then round at most $m+1$ endpoints. In the same layer there are $O(m)$ nearby selected boundaries and the $G$ points number $O(mw(2P)+m)$. An active height transfer uses at most $P/q_j+1$ points in one residue class. There is at most one transition interval here and its length is $O(P/m+w(P))$. Thus the total number transferred out of either principal colour, even on the whole layer, is $O(P/k)$ by \eqref{eq:scales}. The discrepancy from half the length of a layer prefix has this same bound. For $2^K\le X<2^{K+1}$, summing up to the last partial layer gives the claimed $O(X/\log X)$, since $\sum_{k=1}^K2^k/k=O(2^K/K)$ (split the sum at $K/2$). Translating the chosen integer tail onto $\N$ changes the arguments of the counting functions by a fixed integer. This completes the proof of Theorem~\ref{th:construction}.

For the model in Section~\ref{sec:dyadic-model}, suppress the split batches and keep the timetable for selections and heights. The single phase $1$ gives an absolute separation constant in Lemma~\ref{lem:grid}(2). With no transition intervals, the proofs of Lemma~\ref{lem:local} and Proposition~\ref{prop:third} apply using only the boundary and height transfers. There is one boundary per layer and $q_j\asymp k$ at an active height operation, so these transfers still cost $O(2^k/k)$ per layer and $O(X/\log X)$ in total. The endpoint calculation in Section~\ref{sec:dyadic-model} now gives a permutable set of upper density $2/3$, as used in \eqref{eq:sum}.

\begin{proposition}[Sharpness for one split per layer]\label{prop:one-split}
Suppose the phase grid starts with one leaf and each layer splits at most one leaf into three for the next layer. Give each leaf one nominal principal colour and allow arbitrary transfers from that colour to $E$. For infinitely many integers $X$,
\[
       \max_{S\in\{R,B\}}\big|S(X)-X/2\big|\gg X/\log X.
\]
\end{proposition}
\begin{proof}
In layer $[P,2P)$, $P=2^k$, there are at most $2k+1$ leaves, since a split adds two. The longest leaf therefore covers a numerical interval of length at least $P/(2k+1)$. The other principal colour $S$ is absent throughout that leaf, even after transfers to $E$. For large $k$ let $u,v$ be its first and last integers. Then $v-u\ge P/(2k+1)-2$ and $S(u)=S(v)$. The discrepancies $S(u)-u/2$ and $S(v)-v/2$ differ by $(v-u)/2$, so one has absolute value at least $(v-u)/4$. Both endpoints are of order $P$, which gives the bound in every sufficiently large layer. For the construction of Theorem~\ref{th:construction}, translating the tail shifts these endpoints by a fixed integer and changes their discrepancies by $O(1)$.
\end{proof}

\begin{corollary}[Counts modulo odd integers]\label{cor:odd-moduli}
For the partition constructed in Theorem~\ref{th:construction}, write $S(X;d,a)=|\{n\in S:n\le X,\ n\equiv a\pmod d\}|$. Uniformly for $X\ge2$, odd $d\ge1$ and $a\bmod d$,
\[
 S(X;d,a)=\frac{X}{2d}+O\!\left(\frac{X}{d\log X}+(\log X)^2\right)
 \qquad(S=R,B).
\]
In particular the relative error is $O(1/\log X)$ for all odd $d\le X/(\log X)^3$.
\end{corollary}
\begin{proof}
Work first before translation. In any real interval of length $\ell$, a residue class modulo $d$ occurs $\ell/d+O(1)$ times. On a prefix of length $\ell$ in layer $[P,2P)$, Lemma~\ref{lem:grid}(1) gives each nominal colour total length $\ell/2+O(P/k)$ in $O(k)$ intervals. Its count in the given class is therefore $\ell/(2d)+O(P/(dk)+k)$.

The boundary neighbourhoods and the transition interval, if present, occupy $O(k)$ intervals of total length $O(P/k)$ by the layer bounds above. They remove $O(P/(dk)+k)$ points of the class. A height transfer is confined to a single residue modulo the power of two $q_j\asymp k$. Since $d$ is odd, the Chinese remainder theorem places the transferred points congruent to $a\bmod d$ in one class modulo $dq_j$. There are at most $P/(dq_j)+1$ such points. Thus the stated layer error holds after all transfers. For $K=\lfloor\log_2 X\rfloor$, summing the two error terms gives $O(2^K/(dK)+K^2)$, uniformly in the class. Removing the fixed initial segment and translating only shifts the residue and changes the estimate by $O(1)$ uniformly in $d,a$.
\end{proof}

\section{A density gap for one permutable set}\label{sec:upper}

\subsection{Parity in the interior of a progression}
Sharma proved that the first $\lfloor n/2\rfloor-6$ entries of a progression-avoiding permutation of $[1,n]$ have the same parity \cite[Corollary~2.7.2]{Sharma}. We use a reflection argument to separate the parity classes on an interior interval. An order on an interval of indices is \emph{admissible} if it avoids monotone three-term progressions. Restricting an admissible order to an arithmetic progression and passing to its indices preserves admissibility.

\begin{lemma}\label{lem:interior}
Let $L\ge2$ and give the integer interval $[-L,2L]$ an admissible order. In its restriction to $I=[0,L-1]$, the even and odd indices occur in separate blocks. For each $q=2^s\le L$, the classes modulo $q$ also occur in separate blocks, in some order. If $g$ is the indicator of a prefix of the given order, the means of $g$ on any two index subintervals of $I$ of the same length $u$ differ by $O(u^{-1/2})$.
\end{lemma}
\begin{proof}
On any progression of equally spaced indices the signs of successive comparisons alternate, since two consecutive signs of the same kind would give a monotone triple. Suppose $p$ and $p+(2i-b)d$ for $0\le i\le b$ are present, with $b$ odd. Mark each of the latter indices by $1$ if it precedes $p$, by $0$ otherwise. The marks at $i$ and $b-i$ agree by reflection about $p$. If the marks changed from $i$ to $i+1$, the comparisons on the two mirrored edges would have opposite signs. Their left indices $i$ and $b-i-1$ have the same parity, so alternation gives equal signs. Thus all marks agree. In particular the comparison of $p$ with $p+bd$ agrees with that of $p$ with $p+d$.

Fix $d=2^a$ and one class modulo $d$. For $p<p'$ in this class in $I$ and in different classes modulo $2d$, write $p'=p+bd$ with $b$ odd. The reflected index $p-bd$ is at least $-L$, so the preceding observation applies. Along the entire class in $[-L,2L]$, the signs of step-$d$ comparisons alternate. Therefore the same one of the two classes modulo $2d$ wins every comparison between the two in $I$ (if the left index changes parity, its comparison sign changes as well). First take $d=1$, then repeat inside each successive class. This proves the block assertion.

For a prefix, all its classes modulo $q$ in $I$ are full or empty apart from at most one partial class. Each full class contributes $u/q+O(1)$ indices to any interval of length $u$, and the partial class contributes between $0$ and $u/q+1$. The two means therefore differ by $O(q/u+1/q)$. Choose $q$ a power of two in $(\sqrt{u}/2,\sqrt{u}]$.
\end{proof}

\subsection{A prefix occupying half a nearly full interval}
Fix $\lambda>2$. If the first assertion of Theorem~\ref{th:window} fails, we can find permutable $S_i$, admissible enumerations of them, and $N_i\to\infty$ such that $I_i=[N_i,\lambda N_i]\cap\Z$ has $o(N_i)$ missing points. We may further take consecutive anchors $f_i,f_i+1\in S_i$, with $f_i=o(N_i)$ and both anchors preceding all of $I_i\cap S_i$. Indeed, for each small constant $1/i$ the negated assertion supplies one set with arbitrarily far windows missing fewer than $N/i$ points. Such a set contains a consecutive pair once $i$ is large. Fix a pair and then take a window beyond the largest entry up to the later anchor in its enumeration, with $N_i>if_i$.

Stop the enumeration when $\lfloor |S_i\cap I_i|/2\rfloor$ entries of $I_i$ have appeared. Let $g_i$ be the indicator of the entries of $I_i$ already seen, setting it to zero at holes. For each fixed $q\ge1$ and residue $r\pmod q$, take a common subsequence on which the measures
\[
     \frac q{N_i}\sum_{\substack{n\in I_i\\ n\equiv r\pmod q}}g_i(n)\,\delta_{n/N_i}
\]
converge weakly and $f_i\bmod q$ stabilizes. Here $\delta_t$ denotes unit mass at $t$. To obtain the subsequence, extract diagonally on intervals with rational endpoints, using that the mass of each interval is at most its length plus $O(q/N_i)$. This bound also implies convergence on arbitrary intervals and domination of the limit by Lebesgue measure.

\begin{lemma}\label{lem:homogeneous}
For each $q,r$ the limiting measure has the form $b_{r,q}\,dt$ on $[1,\lambda]$, with $b_{0,1}=1/2$.
\end{lemma}
\begin{proof}
Take an interval $J$ of length $a>0$ and a small displacement $D>0$ for which $J+[-3D,3D]\subset(1,\lambda)$. We compare the means in $J$ and $J+D$. Fix positive integers $u,L$ with $L>3u$. Choose a multiple $d_i$ of $q$ within $q$ of $DN_i/(L-u)$, and take $x$ uniformly among the integers of residue $r$ in $N_iJ$. The extended progression $x+jd_i$, $-L\le j\le 2L$, stays in $I_i$ for all large $i$. Only $o(N_i)$ starts hit a hole, since $L$ is fixed. For every other start $g_i$ marks an admissible prefix. Lemma~\ref{lem:interior} bounds the difference of its means on the first and last $u$ indices of $[0,L-1]$ by $O(u^{-1/2})$. The exceptional starts contribute $o(1)$ on averaging, since both means lie in $[0,1]$.

Averaging the first $u$ shifts changes the residue-class mean on $N_iJ$ by $O(Du/(La))+o(1)$, as only the ends of the interval move, by at most $ud_i$. For the last $u$ shifts the same bound holds relative to $N_i(J+D)$ because $(L-u)d_i=DN_i+O(qL)$. Taking $i\to\infty$, then $L\to\infty$, then $u\to\infty$ shows that $J$ and $J+D$ have equal limiting mass. Any two compact interior intervals of equal length are connected by finitely many sufficiently short translations. Additivity and the length bound on the limit now give a constant density. The half-prefix cut gives $b_{0,1}=1/2$.
\end{proof}

\begin{lemma}\label{lem:halves}
For every $q$ and every $r\pmod q$, one has $b_{r,q}=1/2$.
\end{lemma}
\begin{proof}
Choose a closed interval $J$ of positive length in $(1,\lambda/2)$. For $y\in N_iJ$ the reflection $2y-f_i$ belongs to $I_i$ for large $i$. Apart from $o(N_i)$ choices, that reflection is in $S_i$. If $g_i(y)=1$, the old anchor $f_i$ precedes $y$, so $2y-f_i$ must precede $y$ and already be in the prefix. Apply the same argument to $f_i+1$. Restricting $y$ to $r\pmod q$ and counting in the image intervals gives
\[
       b_{r,q}\le b_{2r-f,2q},\qquad b_{r,q}\le b_{2r-f-1,2q},
\]
where $f$ means the stabilized residue of $f_i$ at the modulus in use. Indeed the image ranges over precisely the corresponding class modulo $2q$ in $2N_iJ-f_i$ or $2N_iJ-f_i-1$. These shifts are $o(N_i)$, and the doubled interval and doubled modulus have the same number of opportunities as the source to leading order.

As $r$ runs through $\Z/q\Z$, the right sides together exhaust the $2q$ classes. The mean of the $b_{r,q}$ at any modulus is $b_{0,1}$. Hence every inequality is an equality. To see the consequence at modulus $q$, put mass $b_{r,q}$ at residue $r$ and send half to each of $2r-f$ and $2r-f-1$ modulo $q$. Before reduction modulo $q$, the two lists of destinations run once through $\Z/(2q)\Z$ with masses $b_{t,2q}/2$. On reducing, the resulting mass at $t$ is $(b_{t,2q}+b_{t+q,2q})/2=b_{t,q}$, so the vector is stationary. From any residue the $2^s$ possible paths of length $s$ reach $2^s$ consecutive integers modulo $q$, once each before reduction, as the choices of subtracting $0$ or $1$ give the binary digits. Thus the transition probabilities tend uniformly to $1/q$. A stationary vector must be constant, with value $b_{0,1}=1/2$.
\end{proof}

\subsection{Sampling a progression}
Take $L=100$. Choose $(x,d)$ uniformly among integer points in $N_i$ times a fixed axis-parallel rectangle of positive area such that $d>0$ and $x+jd\in I_i$ for all $-L\le j\le2L$. Such a rectangle is obtained by taking $x/N_i$ in a small interval about $(1+\lambda)/2$ and $d/N_i$ in a sufficiently small interval of positive numbers. With probability $1-o(1)$ the entire progression is present, since fixing $d$ leaves at most $o(N_i)$ choices of $x$ that hit a hole at each index.

For each $0\le j<L$ the indicator $g_i(x+jd)$ has mean tending to $1/2$, and for distinct $j,k$ the product of the two indicators has mean tending to $1/4$. To see this take $j<k$ and change variables to $(v,w)=(x+jd,x+kd)$. The image is the set of lattice points in a dilated parallelogram satisfying $v\equiv w\pmod{k-j}$, since $d=(w-v)/(k-j)$. In an axis-parallel rectangle inside that parallelogram the sum of $g_i(v)g_i(w)$ in each common residue class factors into two one-dimensional sums. By Lemmas~\ref{lem:homogeneous} and~\ref{lem:halves}, their product is asymptotic to one quarter of the number of pairs in that class. The same argument with one factor replaced by $1$ gives the marginal mean. Approximate the fixed parallelogram by a finite mesh of rectangles and then let the mesh size tend to zero. The boundary rectangles have vanishing relative area. This proves both assertions.

For either parity, let $Y$ be the mean of $g_i$ on its $50$ indices in $[0,L-1]$. Since $(g_i-1/2)^2=1/4$ and the centred cross terms have expectation $o(1)$, we get $\mathbb E[(Y-1/2)^2]=1/200+o(1)$. By Markov's inequality at threshold $1/16$ for this square and the union bound, the probability that either mean is outside $(1/4,3/4)$ is at most $2\cdot16/200+o(1)$. With positive probability both are inside and the extended progression is complete. On the middle interval of a complete progression one parity block precedes the other by Lemma~\ref{lem:interior}. Its prefix therefore leaves one parity entirely unvisited or has visited the other in full. This contradiction proves the positive-proportion assertion of Theorem~\ref{th:window}.

\subsection{Sharpness at the doubling interval}
The endpoint assertion also follows from Geneson's extension lemma \cite[Lemma~3.1]{Geneson}. Given the previously chosen blocks with maximum $M$, one may adjoin $[L+M,2L]$ with $L>2M$ and $\omega(L)>M$. This leaves only $M$ holes in $[L,2L]$ and creates no progression meeting both the old set and the new block. We give the equivalent construction that trims the right endpoint, using the block formula from LeSaulnier and Vijay \cite[proof of Theorem~3]{LV}.
Let $\omega(N)\to\infty$. Starting with $B_0=1$, choose successively integers $A_j>2B_{j-1}$ with $\omega(A_j)>B_{j-1}+1$ and set $B_j=2A_j-B_{j-1}-1$. Take $S=\bigcup_{j\ge1}[A_j,B_j]\cap\N$. In any progression with last term in block $j$, two earlier terms in previous blocks would give a last term at most $2B_{j-1}<A_j$. If the middle term lies in block $j$, the first term is at least $2A_j-B_j>B_{j-1}$. Thus every progression is internal to a block. List the blocks in numerical order and sort each by $\ph$. In $[A_j,2A_j]$ at most $B_{j-1}+1<\omega(A_j)$ integers are missing. Taking, for example, $\omega(N)=\sqrt N$ proves sharpness of the threshold.

\subsection{Pairs across a cut}\label{sec:numeric}
For the numerical bounds we count pairs separated by a cut of the enumeration. In an interval $I$ of $M$ integers, give visited entries mark $1$ and later entries mark $0$. Give each missing integer (a \emph{hole}) an independent fair binary mark. If a visited point $y$ comes after an anchor $a$, the reflection $2y-a$ must already have been visited whenever it belongs to the set. A suitable cut therefore forces both marks to occur frequently in many residue classes. On the other hand, an admissible prefix along an arithmetic progression allows only certain patterns of marks. We compare the resulting lower and upper counts.

Let $Z_M(\Delta)$ be the expected number of differently marked pairs at positive difference $\Delta$ in $I$, and put $Z_M(\Delta)=0$ for $\Delta=0$ or $\Delta\ge M$. For any fixed modulus $q$ write
\begin{equation}\label{eq:markpairs}
 E_{q,M}=\frac{2q}{M^2}\sum_{d\ge1}Z_M(qd)
        =\frac1q\sum_{j\bmod q}2p_j(1-p_j)+o(1),
\end{equation}
where $p_j$ is the expected fraction of ones in class $j$. Indeed, a class of size $n_j$ with $s_j$ ones contributes $s_j(n_j-s_j)$ unordered pairs. Here $n_j=M/q+O(1)$ and $\operatorname{Var}(s_j)\le n_j/4$ by independence at the holes. If every $p_j$ lies in $[t,1-t]$ up to $o(1)$, with $0<t\le1/2$, this gives $E_{q,M}\ge2t(1-t)-o(1)$.

\begin{lemma}[Single-difference estimates]\label{lem:discord}
Let $Q=960$. Uniformly over admissible prefixes on $I$, a missing fraction at most $1/66+o(1)$ gives $E_{Q,M}\le0.266592+o(1)$, and a missing fraction at most $1/43+o(1)$ gives $E_{Q,M}\le0.332288+o(1)$ as $M\to\infty$.
\end{lemma}
Appendix~\ref{app:discord} counts pairs by writing each difference divisible by $Q$ as an index gap times a step along an arithmetic row. The modulus $960$ is the least common multiple of the gaps used. These two estimates suffice in the threefold and fourfold windows. For initial segments we will also count a difference together with its double.

\subsection{The threefold and fourfold windows}
\begin{proposition}\label{prop:numeric}
Every permutable set omits at least $N/33$ integers from $[N,3N]$ and at least $3N/43$ from $[N,4N]$ for all sufficiently large $N$.
\end{proposition}
\begin{proof}
\emph{Extremal windows.} For $C=3,4$, let $\sigma_C$ be the supremum, over permutable $S$, of $\limsup_{N\to\infty}|S\cap[N,CN]|/|[N,CN]\cap\N|$. We use the same extremal observation for $\sigma_C$ and for $\alpha$ on $[1,X]$. For either parameter $v$, choose sets whose corresponding limsups tend to $v$, and windows tending to infinity along which the occupied fractions tend to $v$. For any fixed modulus $m$ we can arrange that every residue has occupied fraction $v+o(1)$ in these windows. Indeed the trace on a class, mapped to its positive integer indices, is permutable. The rescaled window has the original shape up to $O(1)$ endpoints, so each class has limsup at most $v$. Choose each window sufficiently far out that all its class fractions are at most $v+o(1)$. Their average tends to $v$. For $v>0$ each set sufficiently far along the sequence meets every class, since an empty class would bound its limsup by $(1-1/m)v$. Fix an old anchor in each class before choosing the window, and let $M$ denote its length. Take the window sufficiently far out that the entries preceding the anchors and the endpoint shifts they cause cost $o(M)$. The same choice enforces any of the finitely many eventual bounds below on fixed dilates of the window in these classes. Here we use $m=2Q$. The same observation for initial segments will be used below at a finer fixed modulus.

\emph{Reflection at the cut.} Put $w_3=1/66$ and $w_4=1/43$, and suppose $\sigma_C\ge1-w_C$. Each fixed class in an extremal window has hole fraction $d_C+o(1)$, where $d_C=1-\sigma_C\le w_C$. In $I=[N,CN]$ stop when some class $r\bmod Q$ has marked a third of its opportunities in $J=[N,CN/2]$, rounding up. The hole budget ensures this threshold is reached. Every class of $I$ still has at least
\[
                  u_C=\frac{C-2}{3(C-1)}
\]
of its positions still unvisited, up to $o(1)$, holes included. Indeed at least two thirds of each class in $J$ are unvisited and $|J|/|I|=(C-2)/(2(C-1))+o(1)$, counting integer points. For each $t\bmod2Q$ take an old anchor $a\equiv2r-t\pmod{2Q}$. Every marked $y$ of the winning class in $J$ gives a distinct $2y-a$ of class $t$. Apart from $o(M)$ exceptions the image belongs to $I$ and, if present, precedes $y$ by admissibility of $(a,y,2y-a)$. Combining the two lifts of each class modulo $Q$ supplies at least $u_C-o(1)$ marked or missing there. Give holes independent fair marks. If $a_j$ is the visited fraction and $h_j=d_C+o(1)$ the hole fraction, then $p_j=a_j+h_j/2$ satisfies
\[
 u_C-w_C/2-o(1)\le p_j\le1-u_C+w_C/2+o(1).
\]
Equation~\eqref{eq:markpairs} therefore gives a lower bound of $259/968-o(1)$ for $C=3$, using $u_3-w_3/2=7/44$, and $99593/299538-o(1)$ for $C=4$, using $u_4-w_4/2=163/774$. These exceed the respective bounds of Lemma~\ref{lem:discord}. The smaller margin, for $C=4$, is $99593/299538-0.332288>2\cdot10^{-4}$. Bounded hole charges absorb any $o(1)$ excess in the missing fraction. Thus $\sigma_3<65/66$ and $\sigma_4<42/43$, proving both local claims. The same eventual local claims apply to the indices of every fixed arithmetic progression.
\end{proof}

\subsection{Coupled differences and modulus averaging}
A pair at difference $\Delta$ and one at difference $2\Delta$ can both be tested against the same row of marks. For a hole budget $h$ let $b_h(t)$ bound $Z_M(\Delta)/M$ and let $v_h(t)$ bound $2\bigl(Z_M(\Delta)+2Z_M(2\Delta)\bigr)/M$, up to $o(1)$, for $Q\mid\Delta$ and $t=\Delta/M$. Appendices~\ref{app:discord} and~\ref{app:joint-density} construct these bounded piecewise affine bounds. Summing over $\Delta$ samples the doubled differences on a coarser lattice. To use the joint estimate, we choose a cut at a fine modulus and average the pair counts over its dyadic divisors.

\begin{lemma}[Modulus averaging]\label{lem:modulus-average}
Suppose that for every fixed $K\ge0$ there are cuts on intervals of lengths $M\to\infty$ with at most $hM+o(M)$ holes and $E_{2^{K+1}Q,M}\ge \gamma-o(1)$. Then there is a measurable $\psi:[0,1]\to[0,1]$, extended by zero elsewhere, such that
\begin{equation}\label{eq:averaged-profile}
    \psi(t)\le b_h(t),\qquad \psi(t)+2\psi(2t)\le v_h(t)/2\quad\text{a.e. on }[0,1],
    \qquad 2\int_0^1 \psi(t)\,dt\ge \gamma.
\end{equation}
\end{lemma}
\begin{proof}
Fix $K$ and take the corresponding cuts. Set $q_m=2^mQ$, $0\le m\le K+1$. A mark fraction in a coarse class is the weighted average of those in its finer classes. Concavity of $2p(1-p)$ in \eqref{eq:markpairs}, with rounding errors $o(1)$ for these fixed moduli, gives $E_{q_m,M}\ge \gamma-o(1)$ for all $m$ at the same cut.

On $t\ge0$ set $\psi_{m,M}(t)=Z_M(q_m\lfloor Mt/q_m\rfloor)/M$. Its integral over $[0,1]$ is $E_{q_m,M}/2+o(1)$ by summing grid cells. For $\Delta=q_m\lfloor Mt/q_m\rfloor$ we have the exact identity $\psi_{m+1,M}(2t)=Z_M(2\Delta)/M$. Extract simultaneous weak-* limits $z_m$ on $[0,2]$; all vanish above $1$ since the support extends at most $q_m/M$ beyond $1$. The row bounds give $z_m\le b_h$ and $z_m(t)+2z_{m+1}(2t)\le v_h(t)/2$ almost everywhere on $[0,1]$. Indeed the sampled arguments differ from $t$ by at most $q_m/M$, and the finitely many domain boundaries have measure zero. Dilation passes to weak-* limits by substitution against an $L^1$ test function.

Average $z_0,\ldots,z_K$ to obtain $g_K$. Its integral is at least $\gamma/2$ and $g_K\le b_h$. Summing the coupled inequalities gives
\[
  g_K(t)+2g_K(2t)\le v_h(t)/2+
       \frac{2(z_0(2t)-z_{K+1}(2t))}{K+1}\le v_h(t)/2+\frac2{K+1}.
\]
Now let $K$ tend to infinity. A weak-* subsequential limit of $g_K$ satisfies \eqref{eq:averaged-profile}; the bounded sequences admit subsequences since $L^1$ on the interval is separable.
\end{proof}

For $s\in(1/2,1]$, the inequalities for $\psi$ bound both a single term $2^{-j}\psi(s/2^j)$ and the sum of two adjacent terms. Appendix~\ref{app:joint-density} covers the first twenty terms by these bounds, integrates over $s$, and accounts for the tail. Its two finite certificates give
\begin{equation}\label{eq:profile-prices}
\begin{array}{c|cc}
 h & 2/41 & 1/18 \\ \hline
 \text{upper bound on }2\int_0^1 \psi & 0.463062 & 0.493890 .
\end{array}
\end{equation}
Thus it suffices to construct, for each fixed $K$, a cut at modulus $2^{K+1}Q$ that exceeds the corresponding entry. The next two proofs construct these cuts. The verifier also checks both strict comparisons with $K=4095$, allowing the finite averaging error $2/(K+1)=1/2048$ derived in Appendix~\ref{app:joint-density}.

\subsection{The upper-density cut}

\begin{proposition}\label{prop:joint-alpha}
Every permutable set has upper density at most $39/41$.
\end{proposition}

\begin{proof}
Suppose $h=1-\alpha\le2/41$. Fix an arbitrary $K$, and put $q_*=2^{K+1}Q$. Apply the extremal-window observation of Proposition~\ref{prop:numeric} with modulus $12q_*$. Thus the hole fraction in each fixed class is $h+o(1)$ in the chosen initial segments $[1,X]$. Old anchors in all required classes can be fixed before choosing these intervals.

Measure hole mass in each class in units of $X$ divided by its modulus. The total mass is $h+o(1)$, and any fixed initial segment $[1,sX]$ has mass at least $sh-o(1)$ by the definition of $\alpha$ on the trace. Proposition~\ref{prop:numeric} gives lower bounds $1/99-o(1)$ on $[X/3,X]$ and $3/172-o(1)$ on $[X/4,X]$. Subtracting the indicated disjoint portions of the total mass gives the three upper bounds needed for the companion points, up to $o(1)$.
\[
\begin{array}{c|c|l}
\text{Companion interval} & \text{Portions subtracted} & \text{Hole mass bound} \\ \hline
[1,X/3]     & [X/3,X]                    & \mu_0=h-1/99 \\[2pt]
[X/6,X/4]   & [1,X/6],\ [X/4,X]         & \mu_1=5h/6-3/172 \\[2pt]
[X/3,X/2]   & [1,X/3]                    & \mu_2=2h/3
\end{array}
\]

Set $a=16/41$ and $b=25/41=1-a$. Take the earlier of the times when a class modulo $3q_*$ has visited an $a$ fraction of its opportunities in $[1,X/2]$, or a $b$ fraction in $[1,X]$. At this cut every class modulo $q_*$ has visited fraction at most $b+o(1)$. If the half-window threshold fires first, a winning class $r$ modulo $3q_*$ supplies at least $aX/(6q_*)-O(1)$ sources. For each desired class $t$ modulo $6q_*$ take an anchor congruent to $2r-t$ there. Reflections of the sources give a visited-or-missing fraction at least $a-o(1)$ in every such class, hence in every class modulo $q_*$.

Suppose the full-window threshold fires first, in class $r$ modulo $3q_*$. Measure source counts in units of $X/(3q_*)$. The visited source mass is $b+o(1)$; at most $a/2+o(1)$ comes from the lower half and at most $1/4+o(1)$ from the final quarter. Hence the visited source mass in $[X/2,3X/4]$ is at least $b-a/2-1/4-o(1)$.

Write a source as $y=f+3d$, with a fixed old anchor $f$ in the appropriate class. The first image is $f+2d=(2y+f)/3$, and requires the companion $f+d=(y+2f)/3$. For a target class $t$ modulo $2q_*$ choose $f\equiv3t-2r\pmod{6q_*}$. The targets are injective in that class and lie in the lower two thirds; the companions lie in one class modulo $q_*$ in $[1,X/3]+O(f)$. Combining the two target lifts gives a visited-or-missing fraction at least $(2/3)b-2\mu_0-o(1)$ in each class modulo $q_*$.

For the second image use only the middle-quarter sources and target $f+4d=(4y-f)/3$. Choose $f\equiv4r-3t\pmod{12q_*}$ for $t$ modulo $4q_*$. The two required companions $f+d,f+2d$ lie in single classes modulo $q_*,2q_*$ in $[X/6,X/4]+O(f)$ and $[X/3,X/2]+O(f)$, respectively. Combining four target lifts gives a further fraction $(4/3)(b-a/2-1/4)-4\mu_1-2\mu_2-o(1)$ in each class modulo $q_*$. For each fixed set the old anchors precede all but finitely many entries. Our choice of extremal windows absorbs those exceptions into $o(X)$. Alternation of adjacent comparisons on the first four terms of $f,f+d,f+2d,f+3d,f+4d$, or on all five for the second target, forces each retained target to precede its source when its stated companions are present. The two target ranges occupy disjoint lower two-thirds and upper-third intervals, apart from $o(X)$ boundary points. Their combined visited-or-missing contribution is therefore at least
\[
             2b-\frac23a-\frac13-\mathcal L-o(1),
 \qquad
 \mathcal L=2\mu_0+4\mu_1+2\mu_2
           =\frac{20}{3}h-\frac2{99}-\frac3{43}.
\]
The endpoint values are
\[
 \mathcal L\le\frac{41057}{174537},\qquad
 2b-\frac23a-\frac13-\frac{41057}{174537}-a
                       =\frac{94}{174537}>5\cdot10^{-4}.
\]
Thus this stopping case also gives visited-or-missing fraction at least $a-o(1)$ in every class.

Give the holes independent fair marks. In each class modulo $q_*$ the expected marked fraction satisfies $a-h/2-o(1)\le p_j\le b+h/2+o(1)$. Since $h\le2/41$, \eqref{eq:markpairs} gives
\[
       \frac{15}{41}-o(1)\le p_j\le\frac{26}{41}+o(1),
       \qquad E_{q_*,X}\ge\frac{780}{1681}-o(1).
\]
For every fixed $K$ these cuts use at most $(2/41)X+o(X)$ holes. Lemma~\ref{lem:modulus-average} gives $2\int\psi\ge780/1681$, exceeding the upper bound $0.463062$ in \eqref{eq:profile-prices} by more than $9.4\cdot10^{-4}$.
\end{proof}

\subsection{The lower-density cut and its mirror envelope}

\begin{proposition}\label{prop:joint-beta}
For every permutable set $S$ and every fixed $c>0$, infinitely many $X=\lfloor c2^k\rfloor$ satisfy
\[
                        |[1,X]\setminus S|>X/18.
\]
In particular $\beta\le17/18$.
\end{proposition}

\begin{proof}
Put
\[
       \varepsilon=\frac1{18},\qquad
       h_*=\frac2{41},\qquad
       \kappa=\frac{21085}{18204}.
\]
The value of $h_*$ follows from Proposition~\ref{prop:joint-alpha}. Suppose that $H(X_k)\le\varepsilon X_k$ for all sufficiently large $k$, where $H(X)=|[1,X]\setminus S|$ and $X_k=\lfloor c2^k\rfloor$. Fix $K$, put $q_*=2^{K+1}Q$, and fix an old anchor in every nonempty class modulo $2q_*$. Let $T_k$ be the first time a class modulo $q_*$ has visited half its positions in $[1,X_k]$, rounding up. The total hole budget makes this threshold attainable. Since $T_k\to\infty$, infinitely many $k$ satisfy $T_{k-1}\le T_k$.

At time $T_k$ write $a_j,h_j$ for the visited and missing fractions in class $j$ modulo $q_*$. Let $r$ attain the threshold at $T_{k-1}$ and put $\tau(j)=2r-j\pmod{q_*}$. For either lift $t$ of $j$ modulo $2q_*$, an anchor $f\equiv2r-t$ sends the visited sources $y$ of the preceding cut into class $t$ by $y\mapsto2y-f$. Their images in $[1,X_k]$ are visited or missing, apart from $O_{S,q_*}(1)$ anchor and endpoint exceptions. Each available lift thus contributes at least $X_k/(4q_*)-O_{S,q_*}(1)$ images. If $e_j$ counts the empty children of $\tau(j)$, then
\[
 0\le a_j\le\min(1/2,1-h_j)+o(1),\qquad a_j+h_j\ge1/2-e_j/4-o(1).
\]
Since $\tau$ is an involution, $e_{\tau(j)}$ counts the empty children of $j$. Each has hole fraction one, and every other child, pulled back to its indices, has hole fraction at least $h_*-o(1)$ by Proposition~\ref{prop:joint-alpha}. Hence
\[
                    h_j\ge h_*+(1-h_*)e_{\tau(j)}/2-o(1).
\]

Define $F_m(x)=\min(1-x,x+m/2)^2$. We use the inequality
\begin{equation}\label{eq:new-mirror-envelope}
 F_m(x)+F_n(y)
       \le2h_*^2+\kappa(x+y-2h_*)
\end{equation}
whenever
\[
 x\ge h_*+(1-h_*)n/2,\quad
 y\ge h_*+(1-h_*)m/2,\quad x,y\le1.
\]
To verify it, on each side of its bend $(2-m)/4$ the function $F_m$ is convex. After subtracting the affine right side of \eqref{eq:new-mirror-envelope}, it suffices to check endpoints and bends in both variables. The largest incremental slopes for the six unordered types $(m,n)=(0,0),(0,1),(0,2),(1,1),(1,2),(2,2)$ are
\[
 \frac{45}{82},\quad\frac{21085}{18204},\quad
 \frac{1513}{1599},\quad\frac{1505}{3198},\quad
 \frac{1489}{9594},\quad-\frac4{1599},
\]
respectively. When the denominator vanishes, both sides of the inequality agree. There are $24$ endpoint pairs to check, all rational; the maximum slope is attained at $(m,n,x,y)=(0,1,43/82,1/4)$.

For $p_j=a_j+h_j/2$ the cut gives $|2p_j-1|^2\le F_{e_j}(h_j)+o(1)$. Since each $F_m$ is $2$-Lipschitz on $[0,1]$, \eqref{eq:new-mirror-envelope} applies to $h_j,h_{\tau(j)}$ up to $o(1)$. Averaging over $j$ and using the total hole budget gives
\[
 E_{q_*,X_k}\ge
       \frac{1-h_*^2-\kappa(\varepsilon-h_*)}2-o(1)
       =\frac{13297159}{26869104}-o(1).
\]
This is available along arbitrarily large windows for every fixed $K$. Apply Lemma~\ref{lem:modulus-average} with budget $1/18$. The cut lower bound exceeds $0.493890$ by more than $9.9\cdot10^{-4}$, contradicting \eqref{eq:profile-prices}. This proves the doubling-sequence assertion. Together with Proposition~\ref{prop:joint-alpha} and the constructions in Section~\ref{sec:third}, it completes Theorem~\ref{th:densities}.
\end{proof}

\paragraph{Open questions.} Is $\beta=1/2$, the density attained by each principal set in Theorem~\ref{th:construction}? The exact value of $\alpha$ is also open. Proposition~\ref{prop:one-split} gives the sharp order for grids with at most one split per layer. Can a different partition into three permutable sets improve all three counting errors in Theorem~\ref{th:construction} to $o(X/\log X)$? The original two-set question asks whether the exceptional set can be eliminated altogether.

\appendix
\section{Construction and separation of the phase boundaries}\label{app:grid}

We prove Lemma~\ref{lem:grid}. In round $r$ choose both new cuts from the grid with denominator $D_r=2^{16r+32}$. We insert the cuts one at a time, maintaining that $\mathcal D(A)$ has no nonconstant three-term progression. Initially $A=\{1\}$ has this property, since the sum of two distinct powers of two is never a power of two. Write $D=D_r=2^b$. All earlier grids are contained in $D^{-1}\Z$. At the first cut of a parent interval of length $T$ use the interval of radius $\eps_rT$ about its first trisection point, and at the second use the interval of this radius about its second trisection point.

Here is a bound for the number of forbidden choices when inserting one new phase $t$. Given a progression of positive ray points, normalize its largest term by a common power of two to put it in $[1,2)$. The three terms in increasing order then have the form
\[
        2^{-i}\alpha_0,\quad 2^{-j}\beta_0,\quad \gamma_0,
        \qquad \alpha_0,\beta_0,\gamma_0\in A\cup\{t\}.
\]
The middle term exceeds half the largest, hence $j\in\{0,1\}$. The smallest term equals $2^{1-j}\beta_0-\gamma_0$, a positive multiple of $1/D$. This implies $0\le i\le b$. For fixed indices and symbols with at least one occurrence of $t$, the progression equation is linear in $t$. With one occurrence its coefficient is nonzero. With two, the one old symbol contributes a nonzero constant. With three, the equation reduces to $2^{-i}+1=2^{1-j}$, which forces $i=j=0$ and all terms equal. Thus each relevant choice forbids at most one phase. If $|A|=m_0$, at most
\[
       2(b+1)\big((m_0+1)^3-m_0^3\big)\le 14(b+1)m_0^2
\]
phases are forbidden.

A child has length between $(1/3-2\eps_r)T$ and $(1/3+2\eps_r)T$. Multiplying these bounds down the tree shows that every depth-$r$ interval has length between $3^{-r}/2$ and $2\cdot3^{-r}$, since $\prod_r(1-6\eps_r)\ge1-\sum_r6\eps_r>1/2$ and $\prod_r(1+6\eps_r)\le\exp(\sum_r6\eps_r)<2$. Hence a parent in round $r$ has $T\ge3^{1-r}/2$. The number of denominator-$D$ grid points available in either interval of choices is at least $2D\eps_r T-1$, which exceeds $14(16r+33)9^r$ for $r\ge1$, since the exponential term in the lower bound divided by $9^r$ is $3\cdot2^{22}(2^{16}/3^5)^r$. Since $m_0\le3^r$ during the round, both cuts can be made. One can, for instance, take the least available grid point each time.

For the prefix integral in Lemma~\ref{lem:grid}, let $V_r$ be the sum of absolute differences of adjacent leaf lengths after round $r$. Within a parent of length $T$, the three new lengths differ from $T/3$ by at most $\eps_rT,2\eps_rT,\eps_rT$, respectively. Their two internal differences contribute at most $6\eps_rT$. At an old junction of lengths $T,T'$ the new difference is at most $|T-T'|/3+\eps_r(T+T')$. Summing gives
\[
                  V_r\le V_{r-1}/3+8\eps_r,
                  \qquad V_0=0,
\]
so $V_r=O(3^{-r})$. During round $r$ the already refined prefix has variation at most $V_r$, the unsplit suffix at most $V_{r-1}$, and their junction costs $O(3^{-r})$. There are between $3^{r-1}$ and $3^r$ leaves. Pairing adjacent full leaves of opposite sign in any prefix and allowing up to two incomplete or unpaired contributions bounds the integral by the variation plus twice the largest length. This proves part~(1).

Finally take $\eta=1/(10^4D^2)$ and normalize $W\in[1,2)$ in part~(2). If $|U+W-2V|\le\eta W$, then $V\ge W/4$, so $W-2V$ is a multiple of $1/(2D)$. For $U<1/(4D)$ this forces $W=2V$, and then $U\le\eta W<W/128$. Otherwise the exponent $i$ in $U=2^{-i}\alpha_0$ satisfies $i\le b+2$. The whole discrepancy is now a multiple of $1/(4D^2)$, and must vanish. The exact progression property proved above forces $U=V=W$. The two-term assertion follows directly from the $1/(2D)$ spacing when $V\ge W/4$, and is vacuous otherwise. Since $m\ge3^{r-1}$, one has $D=2^{16r+32}\le2^{48}m^{11}$, giving $\eta\gg m^{-22}$ as required. The initial one-leaf grid satisfies the same conclusions with $D=1$.

\paragraph{Computational illustration.} The Python script in the source archive takes the least admissible cut at each insertion. With all phases written over the common denominator $D_r$, a pair of numerators $a<b$ gives two possible smallest numerators, $2a-b$ and $b-a$, after normalization of the largest term. The candidate is rejected if either has the same odd part as a phase numerator. Running \texttt{python3 anc/verify\_phase\_grid.py} constructs the first five rounds, ending with $243$ rays. The first candidate is accepted at every insertion in these rounds.

\section{Counting pairs of different marks}\label{app:discord}
For a row of $n$ integers let $D_q$ count differently marked pairs of indices $(i,i+q)$ and put $m_q(n)=(n-q)_+$. Present entries carry the marks of an admissible prefix. Independently give each of the $h$ holes either mark with equal probability. Use the index separations
\[
 \mathcal Q=\{8,12,16,20,24,32,40,48,64,80,96\},\qquad Q=\mathop{\rm lcm}(\mathcal Q)=960 .
\]
The row recurrences also use their positive divisors.

\paragraph{Complete rows.}
For $n\le192$ generate binary words from both words of length one. Require the words obtained by dropping either end and the even and odd traces to pass the tests at shorter lengths. Whenever $x,y$ have opposite parity and $2x-y$ or $2y-x$ lies in the row, their comparison follows the common parity orientation of adjacent comparisons, by the odd-offset argument of Lemma~\ref{lem:interior}. For every such pair with different marks, the parity of its mark 1 must therefore be the same. The program carries these orientation requirements from the two end deletions, reversing the parity names under a shift by one. A reflected triple not covered by either deletion has numerical endpoints $0,n-1$ and centre $(n-1)/2$. It contributes opposite-parity comparisons when $n\equiv3\pmod4$. Induction retains every admissible prefix, and the count at length 192 is 131756. Set $F_q(n)$ to the largest $D_q$ over the retained words. Through $T=384$ extend this upper bound by
\[
 F_q(n)=\min_{1\le j\le192-q}\bigl(F_q(q+j)+F_q(n-j)\bigr)\qquad(n>192).
\]
The two summands account for disjoint sets of starting indices. Correll and Ho count complete admissible orders by a subset recursion \cite[Section~3]{CH}. In our independent check through length $16$, the same recursion retains every prefix that extends to a full order and tests both $F_q(n)$ and the coupled bounds of Appendix~\ref{app:joint-density}. See \path{anc/verify_complete_rows_small.py}.

\paragraph{Rows with holes.}
A short row is specified by its missing positions and the marks of its present positions. Enumerate $h=0,1,2,3,4$ holes through lengths $63,63,63,35,22$, respectively. Extend a retained word by one position, using complement symmetry to fix its first present mark at zero. Require its suffix after deleting the first position to pass the shorter test. For each divisor $d\ge2$ of $n-1$ for which $0,d,\ldots,n-1$ has at least four entries, require that trace, with its induced holes, to pass as well.

To test the order constraints, consider each dyadic class of step $2^a$ in its own index coordinates. Among pairs of opposite parity, encode a comparison by which parity comes first. At a present centre $y$ and odd step $d$, examine $y\pm d,y\pm3d,\ldots$ until a position is missing or outside the row. By the reflection argument of Lemma~\ref{lem:interior}, $y$ precedes all these points or follows them all. Join the comparisons of $y$ with these points into one component and take the transitive closure. Each pair in the original row has a unique such level, determined by the exponent of $2$ in its difference.

A pair of differently marked present points fixes its component's direction, since the mark $1$ must precede the mark $0$. Reject the word if a component is forced in opposite directions, or if the directed graph of forced comparisons across the levels contains a cycle. Every edge agrees with any realizing order, so all genuine prefixes pass. It suffices to use the components with at least two pairs. When all forced directions favour the same local parity, the lexicographic order of low bits (with that parity preferred) respects them, so the graph is acyclic.

For each retained word, a pair of present entries at gap $q$ scores two if its marks differ and zero otherwise. A pair incident to a hole scores one, including a pair of distinct holes. The sum is exactly $2\mathbb E D_q$. Maximize over retained words and masks with the given number of holes. The resulting table has 238 row-length and hole-count pairs; it is generated by \path{anc/verify_prefix_components.cpp} with the option \texttt{--fair}.

\paragraph{Arbitrary rows.}
Let $U_q(n,h)$ bound $\mathbb E D_q$ on length $n$ with exactly $h$ holes. Start with $m_q(n)$ and use the short-row maximum divided by two wherever available. At $h=0$ the program uses $F_q(n)$. For $0<h<20$ and $n>q$, also use the first hole. If $i$ entries precede it and $l=n-i-1$ follow, the complete left part and the right part contribute at most $F_q(i)+U_q(l,h-1)$. There remain $m_q(n)-m_q(i)-m_q(l)$ pairs crossing or touching the hole. Budget one per pair and subtract $1/2$ for each of the hole's neighbours at distance $q$ in the row, since an incident pair has expected score $1/2$. Maximize the resulting bound over $0\le i\le n-h$.

For each prime divisor $p$ of $q$ the two endpoints of a counted pair are in the same class modulo $p$. If these classes have sizes $n_r$, their total contribution is bounded by
\[
 \max_{\substack{\sum h_r=h\\0\le h_r\le n_r}}\sum_{r\bmod p} U_{q/p}(n_r,h_r).
\]
Take the minimum of the applicable bounds. The code stores $2U_q(n,h)$ as an integer.

\paragraph{Charging for holes.}
For $q\in\mathcal Q$, $q\le n\le T$ and $c\in\{0,1/4,\ldots,64\}$ initialize
\[
 A_{q,n}(c)=\max_{0\le h\le\min(20,n)}\bigl(U_q(n,h)-ch\bigr).
\]
Then $\mathbb E D_q\le A_{q,n}(c)+ch$ for every $h$, since the trivial bound applies at $h=20$. Partition the $n-q$ starting indices into blocks of size $k$, truncating at the ends, and choose the boundary offset uniformly modulo $k$. For $n-q\ge k$ both end remainders are uniform on $0,\ldots,k-1$, with an absent remainder counted as zero. A hole occurs in at most $1+q/k$ blocks on average, as the starts whose pairs span it are contained in $q+1$ consecutive indices. A block of $j$ starts uses a row of length $q+j$. Averaging its bound yields
\begin{align*}
 \mathbb E D_q&\le \rho(n-q)+v+wh,\\
 \rho&=A_{q,q+k}(c)/k,\qquad
 v=\frac{2}{k}\sum_{j=0}^{k-1}\bigl(A_{q,q+j}(c)-\rho j\bigr),\qquad
 w=c(1+q/k).
\end{align*}
Compute these triples from the initial table for $k=32,40,\ldots,192$ and integer $3\le c\le24$. For $q+k\le n\le T$ and every table price $c'\ge w$, the table entry $4A_{q,n}(c')$ may be lowered to $\lfloor4(\rho(n-q)+v)\rfloor$ whenever smaller. The rounding uses integrality of $4(\mathbb E D_q-c'h)$.

\paragraph{Integrating over distances.}
Let $I$ contain $M$ integers and $H\le M/b$ holes. For a positive multiple $\Delta$ of $Q$ set $t=\Delta/M$. As in Section~\ref{sec:numeric}, $Z_M(\Delta)$ is the expected number of disagreements at difference $\Delta$. For any $q\in\mathcal Q$ take rows of step $d=\Delta/q$. If $n=\lfloor q/t\rfloor<T$, the rows have lengths $n$ and $n+1$ with respective multiplicities $(n+1)d-M$ and $M-nd$. They partition the holes. This gives the affine upper bound on $Z_M(\Delta)/M$
\[
 \left((n+1)t/q-1\right)A_{q,n}(c)+
 \left(1-nt/q\right)A_{q,n+1}(c)+c/b .
\]
For $n\ge T$ every long-row triple gives the affine bound $\rho(1-t)+vt/q+w/b$. The trivial bound $1-t$ is always available.

Divide $[0,1]$ at $i/384$ and at all $q/n$ with $q\in\mathcal Q$, $q\le n\le T$. On each cell choose the bound smallest at its midpoint and integrate it as its midpoint value times the cell width. By \eqref{eq:markpairs}, $E_{Q,M}$ is twice the Riemann sum of $Z_M(\Delta)/M$ with mesh $Q/M$. Its upper limit is at most twice the sum of the integrals, since the fixed subdivision incurs only $o(1)$ rounding error. The hole coefficients are bounded, so the same result holds when $H/M\le1/b+o(1)$.

Using the fair short-row table in this integral gives $0.266592$ at $b=66$ and $0.332288$ at $b=43$, rounded upward to millionths. These are the bounds in Lemma~\ref{lem:discord}. Run \texttt{python3} \path{anc/verify_density_bound.py} to reproduce both rational comparisons.

\paragraph{Refining the price table.}
Starting with the valid quarter-price tables already constructed, hold
these input tables fixed and apply the same random-offset partition for
$k=8,12,\ldots,192$ and $c=p/4$ with $p=8,9,\ldots,32$.
Put
\[
 R=4A_{q,q+k}(c),\qquad
 V=2\sum_{j=0}^{k-1}4A_{q,q+j}(c)-(k-1)R.
\]
For $n-q\ge k$ the bound is
\[
 \mathbb ED_q\le\frac{R(n-q)+V}{4k}
                   +\frac{p(k+q)}{4k}h.
\]
At every quarter price $p'/4\ge p(k+q)/(4k)$, the new quarter-unit
intercept can be rounded down to $\lfloor(R(n-q)+V)/k\rfloor$.
This uses the integrality of $4\mathbb ED_q-p'h$.
Keep the original rules and add these rules in the long-row integral.
For the single-difference bounds used in Appendix~\ref{app:joint-density}, apply this pass three times, holding its input fixed within each pass. The two local estimates above use the initial price table.

\section{Certificates for coupled differences}\label{app:joint-density}
For the profiles in Lemma~\ref{lem:modulus-average}, we need the separate price of a difference and the joint price of that difference and its double. Appendix~\ref{app:discord} gives the single-difference prices. Here we construct the joint prices and integrate the resulting bounds along the sequence $s,s/2,s/4,\ldots$ for $1/2<s\le1$.

\subsection{Joint row scores and their prices}

Use independent fair marks at holes as in
Appendix~\ref{app:discord}.  If $D_q$ counts differently marked pairs at
index separation $q$ in a row, put
\[
                         J_q=D_q+2D_{2q}.
\]
For a prescribed hole mask and a retained prefix word, score the row by
$4\mathbb E J_q$.  A present discordant pair at gap $q$ scores $4$ and
one at gap $2q$ scores $8$.  A pair incident to at least one hole scores
$2$ or $4$, respectively.  In particular two distinct holes are treated
by independence, just as a pair with one hole.  The maximum is taken over both gap contributions on the same word.

The short-row calculation uses all comparison components, forced
directions and acyclicity tests from Appendix~\ref{app:discord}, with the
same row-length limits $63,63,63,35,22$ for $0,1,2,3,4$ holes.  Its gap set
is
\[
 \mathcal Q_J=\{1,2,3,4,6,8,12,16,24,32,48,64\}.
\]
Every member divides $Q=960$.  The resulting table is
\path{anc/short_rows_joint_doubling.txt}.  Generate it with \path{anc/verify_joint_prefix_rows.cpp}, which tests the same prefix constraints as the single-gap enumerator and maximizes the joint score.
For complete rows through length $192$, maximize the same score over the
retained complete-row prefix words used in Appendix~\ref{app:discord}.
These bounds are stored in
\path{anc/complete_rows_joint_doubling.txt}; their generator is
\path{anc/generate_joint_complete_rows.py}.

Let $T_q(n,u)$ bound $4\mathbb E J_q$ on a row of length $n$ with $u$ holes.
At $u=0$ use the smaller available complete-row bounds.  For arbitrary
holes, an initial bound is the exact maximum of $4D_q+8D_{2q}$ over all
binary words, with no ordering condition.  This maximum is computed by
splitting into classes modulo $q$ and using a two-bit dynamic program on
each resulting chain.  It also bounds fair-hole expectations, since those
are averages of scores of full binary words.

The first-hole and residue-split recurrences apply to this joint score.
Write $m_g(n)=(n-g)_+$ and suppose the first hole has $i$
entries before it and $\ell=n-i-1$ after it.  Set
\[
 A_g=m_g(n)-m_g(i)-m_g(\ell),\qquad
 e_g=\mathbf1_{i\ge g}+\mathbf1_{\ell\ge g}.
\]
The contribution of pairs not wholly on one side of the hole is at most
\[
                       4A_q+8A_{2q}-2e_q-4e_{2q}.
\]
The subtraction accounts for the pairs incident to the first hole, whose
expected disagreement is exactly one half.  Add the complete-row bound
on the left and $T_q(\ell,u-1)$ on the right, then maximize over
$0\le i\le n-u$.  For a prime divisor $p$ of $q$, both types of pair
also lie within a class modulo $p$, so the hole-budget convolution of
the bounds $T_{q/p}(n_r,u_r)$ is valid.  Taking minima with the direct
table and the unrestricted bound gives the stored arbitrary-row bounds
for $n\le192$; the first-hole recursion is stopped at $u=20$.

For each integer $0\le p\le256$, form the integer price intercept
\[
 R_{q,n}(p)=
 \max_{0\le u\le\min(20,n)}\bigl(2T_q(n,u)-pu\bigr).
\]
Thus
\begin{equation}\label{eq:joint-row-price}
      2\mathbb E J_q\le\frac{R_{q,n}(p)+pu}{4}.
\end{equation}
This is valid also for $u>20$: at $u=20$ the unrestricted bound is
retained, and increasing $u$ only increases the right side.  Equivalently,
the price for $\mathbb E J_q$ is $p/8$.
All these operations use integers.

For the single-gap bounds use the price tables from
Appendix~\ref{app:discord}, followed by three successive applications of
its sliding refinement.  Each pass holds its input tables fixed and
adds only bounds justified by the random-offset partition formula.  The
intercept rounding and all hole charges therefore remain valid.

Now consider an interval of $M$ integers with at most $hM+o(M)$ holes, where $h$ is a fixed fraction. Use the expected counts $Z_M(\Delta)$ from Section~\ref{sec:numeric}.
For $\Delta$ a positive multiple of $Q$, the single-gap row bounds give
an upper envelope $b_h$ for $Z_M(\Delta)/M$.
The joint prices give an upper envelope $v_h$ for
$2\{Z_M(\Delta)+2Z_M(2\Delta)\}/M$.
For example, if $t=\Delta/M$, $n=\lfloor q/t\rfloor<192$, the rows of
step $\Delta/q$ and \eqref{eq:joint-row-price} give the valid affine bound
\begin{equation}\label{eq:joint-affine-bound}
 v_h(t)\le
 \frac{((n+1)t/q-1)R_{q,n}(p)
             +(1-nt/q)R_{q,n+1}(p)+ph}{4},
 \qquad \frac q{n+1}\le t\le\frac qn .
\end{equation}
Here $v_h$ can be defined as the minimum of these valid bounds and the
trivial bound
\[
                   2(1-t)+4(1-2t)_+.
\]
The single-gap envelope is defined analogously, including its valid
long-row bounds and the trivial bound $1-t$.  Bounded hole prices absorb
the $o(M)$ excess in the hole budget.  All envelopes used by the
certificates are bounded and piecewise affine on their stated domains.

\subsection{Finite covers of the continuous difference path}

For $1/2<s\le1$, set $x_j(s)=2^{-j}\psi(s/2^j)$, $j\ge0$.
The first two inequalities in \eqref{eq:averaged-profile} give
\begin{align*}
 x_j(s)&\le 2^{-j}b_h(s/2^j),\\
 x_{j-1}(s)+x_j(s)&\le2^{-j-1}v_h(s/2^j)
                                      \qquad(j\ge1).
\end{align*}
To bound $x_0+\cdots+x_{\ell-1}$, cover the indices
$\{0,\ldots,\ell-1\}$ by singleton bounds and adjacent-pair bounds.
The sum of the chosen bounds controls the whole sum, since every covered term is nonnegative.

For $\ell=20$, partition $[1/2,1]$ into rational cells using all relevant breakpoints $2^j q/n$. On each cell $[u,v]$ the certificate selects affine bounds and a cover. If their sum is $A+Bs$, the cell contributes $2A(v-u)+B(v^2-u^2)$ to the upper bound on
\[
       2\int_0^1\psi(t)\,dt
         =2\int_{1/2}^1\sum_{j\ge0}x_j(s)\,ds .
\]
The omitted tail contributes at most $2^{1-\ell}=2^{-19}$ since $0\le\psi\le1$.
The modulus average at finite $K$ contributes a separate error. For $g_K$ in Lemma~\ref{lem:modulus-average}, the adjacent-pair bound at index $j$ has an additional term $2^{1-j}/(K+1)$. Each edge occurs at most once per cover. Since $\sum_{j\ge1}2^{1-j}=2$ and $2\int_{1/2}^1 ds=1$, the normalized integral increases by at most $2/(K+1)$.

For each hole budget the supplied certificate specifies the affine bounds and covers on 727 rational cells. The verifier checks the source and domain of each bound, verifies the cover, and sums the exact integrals with the tail. Rounding upward to millionths gives
\[
\begin{array}{c|c|c}
 h&\text{upper bound on }2\int_0^1 \psi&\text{cut lower bound}\\ \hline
 2/41&0.463062&780/1681\\
 1/18&0.493890&13297159/26869104 .
\end{array}
\]
Run \texttt{python3} \path{anc/verify_joint_density_bound.py} to reproduce both comparisons. The commands in \path{anc/README.txt} regenerate the input tables and check the row scores on short admissible orders.

\end{document}